\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Graphs with few negative eigenvalues}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\NPO}{\mathrm{NPO}}
\newcommand{\np}{n^+}
\newcommand{\nz}{n^0}
\newcommand{\nm}{n^-}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\had}{\circ}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\file}[1]{\texttt{#1}}

\title[Graphs with few negative eigenvalues]{Graphs with few negative eigenvalues}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $f(q)$ be the largest number of vertices of a graph whose adjacency matrix has at most $q$ nonpositive eigenvalues. Mohar asked
whether $f(q)=O(q^2)$. Elphick, Kumar, Pragada and Jung Spier showed in 2026 that $f(q)$ is at least of order $q^{7/3}$ for infinitely
many $q$, while the known upper bounds are exponential. We prove that $f(q)\le2^{O(\sqrt q\log q)}$. So a graph with $q\ge2$ negative
eigenvalues has at most $2^{O(\sqrt q\log q)}$ positive ones. The proof uses a method of Lovett and Rothvoss for the log-rank problem
and halves the number of negative eigenvalues again and again. For small $q$ we prove an inequality: if $\lambda_2,\dots,\lambda_p$ are
the positive eigenvalues of a graph except the largest one, and $q$ is the number of negative ones, then
$(\lambda_2+\dots+\lambda_p)^2\le\binom{q+2}2(\lambda_2^2+\dots+\lambda_p^2)$. The constant is asymptotically best possible. Together with
the determinant this gives $f(5)\le33$ and $f(6)\le63$, where bounds for Ramsey numbers give $201$ and $701$. With the value $f(5)=21$,
which was found by computer, it gives $f(6)\le49$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Positive and negative eigenvalues}

All graphs in this paper are finite and have no loops or multiple edges. The adjacency matrix $A(G)$ of a graph $G$ has the entry
$a_{uv}=1$ if the vertices $u$ and $v$ are adjacent, and $a_{uv}=0$ otherwise. In particular $a_{uu}=0$. The eigenvalues of $G$ are the
eigenvalues of this symmetric matrix, counted with multiplicity. They are real, and their sum is the trace, which is $0$. We write
$\np(G)$, $\nz(G)$ and $\nm(G)$ for the numbers of positive, zero and negative eigenvalues, and $k(G)=\nz(G)+\nm(G)$ for the number of
nonpositive ones.

Here are three examples. The complete graph $K_n$ has the eigenvalue $n-1$ once and $-1$ with multiplicity $n-1$, so $k(K_n)=n-1$. A
graph with $n$ vertices and without edges has only the eigenvalue $0$, so its number $k$ is $n$. The pentagon has the eigenvalues $2$,
$(\sqrt5-1)/2$ (twice) and $-(\sqrt5+1)/2$ (twice), so only two of its five eigenvalues are not positive.

How many vertices can a graph have if only a few of its eigenvalues are not positive? Let $f(q)$ be the largest number of vertices of a
graph $G$ with $k(G)\le q$. If $H$ is an induced subgraph of $G$, then $k(H)\le k(G)$. So a graph with $k(G)\le q$ contains neither
$K_{q+2}$ nor $q+1$ vertices without an edge between them, and by Ramsey's theorem $f(q)$ is finite. In an equivalent form, as the largest
rank of a graph with at most $q$ negative eigenvalues, this function was introduced by Akbari, Cameron and Khosrovshahi \cite{ACK}, see
\cite[Section 5]{ABDLR}. Charles, Farber, Johnson and Kennedy-Shaffer \cite{CFJK} write $\NPO(k)$ for the
smallest $n$ such that every graph with at least $n$ vertices has at least $k$ nonpositive eigenvalues. So
\[
  \NPO(k)=f(k-1)+1 .
\]
The question has a second form, which goes back to Torga\v{s}ev \cite{T}: how many positive eigenvalues can a graph with $q$ negative
eigenvalues have? The answer is $f(q)-q$, see \cite[Section 2]{EKPS} and Lemma~\ref{lem:basic}(d).

\subsection{What was known}

Charles, Farber, Johnson and Kennedy-Shaffer \cite{CFJK} proved that $f(1),\dots,f(4)$ are $2,5,9,15$, and that
\begin{equation}\label{eq:known}
  \frac{(q+1)(q+2)}2\le f(q)<R(q+1,q+2)\qquad(q\ge4),
\end{equation}
where $R$ denotes the Ramsey numbers. The lower bound comes from a graph $W(k)$ with $k=q+1$. Its vertices are $k$ points and the
$k(k-1)/2$ pairs of these points. Any two points are adjacent, two pairs are adjacent if they are disjoint, and a point is adjacent to
the pairs that contain it. The upper bound can be sharpened a little to $f(q)<R(K_{q+2}-e,K_{q+1})$, where $K_{q+2}-e$ is a complete
graph without one edge \cite[Section 5]{ABDLR}. For $q=5$ this gives $f(5)\le201$. The companion paper \cite{Ir} shows with a computer
that $f(5)=21$.

Mohar asked whether $f(q)=O(q^2)$. In September 2026 Elphick, Kumar, Pragada and Jung Spier \cite[Theorem 1.5]{EKPS} showed that this is
not so: for infinitely many $q$ there are graphs with $q$ negative eigenvalues, without the eigenvalue $0$, that have at least
$c\,q^{7/3}$ positive ones. From above much less was known. According to \cite{EKPS}, only an upper bound that is exponential in $q$ was
known. Bounds of this kind follow from \eqref{eq:known}, and the best one that we know uses that $R(k,k)\le3.8^k$ for large $k$,
see \cite[Section 2]{R}. Whether $f(q)$ is bounded by a polynomial in $q$ is posed as a problem in \cite{AEKPT} and \cite{EKPS}.

\subsection{Results}

\begin{theorem}\label{thm:growth}
There is a constant $C$ such that $f(q)\le2^{C\sqrt q\log q}$ for all $q\ge2$. In other words, $\NPO(k)=2^{O(\sqrt k\log k)}$, and every
graph with $q\ge2$ negative eigenvalues has at most $2^{C\sqrt q\log q}$ positive ones.
\end{theorem}

We do not know an earlier upper bound that is not exponential in $q$. The theorem does not decide whether there is a polynomial bound.

\begin{theorem}\label{thm:inequality}
Let $G$ be a graph with at least one edge, let $\lambda_1\ge\lambda_2\ge\dots\ge\lambda_p$ be its positive eigenvalues, and let $q$ be the
number of its negative ones. Then
\begin{equation}\label{eq:main}
  (\lambda_2+\dots+\lambda_p)^2\le\frac{(q+1)(q+2)}2\,\bigl(\lambda_2^2+\dots+\lambda_p^2\bigr).
\end{equation}
\end{theorem}

For $N$ equal numbers the square of the sum is $N$ times the sum of the squares, and for unequal numbers the factor is smaller. In this
sense the positive eigenvalues without the largest one count for at most $(q+1)(q+2)/2$ eigenvalues, however many there are. For example,
the pentagon has $q=2$, and $\lambda_2=\lambda_3=(\sqrt5-1)/2$. The left side of \eqref{eq:main} is $(\sqrt5-1)^2=1.527\dots$, and the
right side is $6\cdot2\cdot(\sqrt5-1)^2/4=4.583\dots$.

\begin{theorem}\label{thm:small}
\textup{(a)} $f(5)\le33$, $f(6)\le63$, $f(7)\le114$, $f(8)\le208$ and $f(9)\le384$.

\textup{(b)} $f(6)\le49$, $f(7)\le98$, $f(8)\le185$, $f(9)\le353$ and $f(10)\le710$.
\end{theorem}

Part (a) uses the value $f(4)=15$ from \cite{CFJK}. Part (b) uses the value $f(5)=21$ from the companion paper \cite{Ir}, which is a computer
result. The other results of this paper do not depend on \cite{Ir}. Table~\ref{tab:bounds} compares the two parts with the bounds from Ramsey numbers
and goes a little further. Theorem~\ref{thm:growth} is proved in Section~\ref{sec:growth}, which does not need Sections~\ref{sec:inequality}
and~\ref{sec:small}.

\subsection{Methods and related work}\label{sec:related}

The proof of Theorem~\ref{thm:growth} is close to the work on the log-rank problem in communication complexity. We write the adjacency
matrix as $Y-W$ with positive semidefinite matrices $Y$ and $W$, where $W$ has rank $q$. As the trace of the adjacency matrix is $0$, the
two traces are equal, and since $W$ has small rank, they are small. So the entries of the adjacency matrix are inner products of short
vectors. For such matrices Lovett \cite{L} found large sets $X$ and $Y$ of rows and columns such that almost all entries in $X\times Y$ are
equal. Rothvoss \cite{Ro} gave a short proof with random hyperplanes, which we use (Lemma~\ref{lem:rectangle}). Between two sets of
vertices with this property the numbers of negative eigenvalues nearly add up, so one of the two sets has only about half of them. This is
similar to the recursion for the rank of Nisan and Wigderson \cite{NW}. One difficulty is new. For matrices of small rank one can get rid
of the few exceptional entries (Gavinsky and Lovett, see \cite{L}), but our matrices have large rank. Instead we show that many negative
eigenvalues that are not too small can already be seen in a small set of vertices (Lemma~\ref{lem:sample}), and small sets can avoid the
exceptional entries.

Theorem~\ref{thm:inequality} is a relative of the absolute bound for strongly regular graphs of Delsarte, Goethals and Seidel \cite{DGS}, which
says that a strongly regular graph with $q$ negative eigenvalues has at most $q(q+1)/2$ positive ones, see \cite[Section 1]{AEKPT}. Akbari,
Elphick, Kumar, Pragada and Tang \cite{AEKPT} conjectured that this holds for all graphs, but the graphs $W(k)$ and those of \cite{EKPS} show
that it does not. Theorem~\ref{thm:inequality} says what remains true for all graphs: if there are more positive eigenvalues, they cannot be
of similar size. The proof uses entrywise products like the proofs of the absolute bound. Such products of matrices made from the adjacency
matrix were used before for bounds on single eigenvalues of regular graphs \cite{BRST,Ih} and on sums of the large eigenvalues of graphs
without very negative ones \cite{JMTZ}. We have not found inequality \eqref{eq:main} in the literature.

\section{Tools}\label{sec:tools}

For a real symmetric matrix $M$ let $\np(M)$, $\nz(M)$, $\nm(M)$ be the numbers of its positive, zero and negative eigenvalues and
$k(M)=\nz(M)+\nm(M)$. The following facts are standard.
\begin{enumerate}
\item[(F1)] $\nm(M)$ is the largest dimension of a space of vectors on which the form $x^TMx$ is negative for $x\ne0$, and $k(M)$ is the
largest dimension of a space on which it is nowhere positive. The same is true for $\np(M)$ with the opposite sign. So for a principal
submatrix $M'$ of $M$ none of the numbers $\np$, $\nm$ and $k$ is larger than for $M$.
\item[(F2)] If $M=B+C$, where $B$ is positive semidefinite of rank at most $R$ and $x^TCx\le0$ for all $x$, then $\np(M)\le R$. Indeed, the
form $x^TMx$ is nowhere positive on the kernel of $B$.
\item[(F3)] If $D$ is invertible, then $DMD^T$ has the same numbers $\np$, $\nz$ and $\nm$ as $M$ (Sylvester).
\end{enumerate}
A vertex $u\ne v$ that is not adjacent to $v$ is called a non-neighbor of $v$.

\begin{lemma}\label{lem:basic}
Let $G$ be a graph and $q\ge1$.

\textup{(a)} $f(q)\ge f(q-1)+2$, where $f(0)=0$.

\textup{(b)} If $k(G)\le q$, then every vertex of $G$ has at most $f(q-1)$ non-neighbors.

\textup{(c)} If $k(G)\le q$ and $G$ has at least $f(q-1)+2$ vertices, then $\nz(G)=0$ and $\nm(G)=q$.

\textup{(d)} If $\nm(G)=q$, then $\np(G)\le f(q)-q$.
\end{lemma}

\begin{proof}
(a) Add a component $K_2$ to a graph. It has the eigenvalues $1$ and $-1$.

(b) Let $H$ be the graph on the non-neighbors of $v$. On $v$ and $H$ together the graph has the eigenvalues of $H$ and in addition the
eigenvalue $0$, because $v$ is isolated there. So $k(H)+1\le k(G)\le q$.

(c) and (d) use that $G$ has an induced subgraph $S$ with $\np(S)=\np(G)$, $\nm(S)=\nm(G)$ and $\nz(S)=0$ \cite[Lemma 2.3]{EKPS}. Indeed, a
symmetric matrix of rank $r$ has a nonsingular principal submatrix of order $r$, and by (F1) its numbers $\np$ and $\nm$ cannot be larger
than those of the whole matrix. As both pairs have the sum $r$, they are equal.

For (d) we have $k(S)=q$, so $S$ has at most $f(q)$ vertices, and it has $\np(G)+q$ of them. For (c) let $n$ be the number of vertices of
$G$ and $z=\nz(G)$. Then $S$ has $n-z$ vertices and $k(S)=\nm(G)\le q-z$, so $n-z\le f(q-z)$. If $z\ge1$, then $f(q-z)\le f(q-1)-2(z-1)$ by
(a), and $n\le f(q-1)-z+2\le f(q-1)+1$. If $z=0$ and $\nm(G)\le q-1$, then $n\le f(q-1)$. Both contradict the assumption.
\end{proof}

\section{The inequality}\label{sec:inequality}

\begin{proof}[Proof of Theorem~\ref{thm:inequality}]
Let $z$ be a unit eigenvector for $\lambda_1$, let $Y$ be the sum of $\lambda_ie_ie_i^T$ over $i=2,\dots,p$, and let $W$ be the sum of
$\nu_jg_jg_j^T$ over $j=1,\dots,q$. Here $-\nu_1,\dots,-\nu_q$ are the negative eigenvalues, and $z$, the $e_i$ and the $g_j$ are orthonormal
eigenvectors. Then $A(G)=\lambda_1zz^T+Y-W$. We put
\[
  X=W-\lambda_1zz^T,\qquad\text{so that}\qquad A(G)=Y-X .
\]
Let $y_v=Y_{vv}\ge0$. Since $A(G)$ has the diagonal $0$, we have $X_{vv}=y_v$ and $X_{uv}=Y_{uv}-a_{uv}$ for $u\ne v$. Let $\had$ denote the
entrywise product of matrices or vectors, and let
\[
  M=X\had X+X .
\]
The idea is that $x^2+x$ is small if $x$ is close to $0$ or to $-1$. In our case
\begin{equation}\label{eq:entries}
  M_{vv}=y_v(1+y_v),\qquad M_{uv}=\begin{cases}Y_{uv}(Y_{uv}+1)&\text{if $u\ne v$ are not adjacent,}\\ (Y_{uv}-1)Y_{uv}&\text{if $u$ and $v$ are
  adjacent.}\end{cases}
\end{equation}
So $|M_{uv}|\le|Y_{uv}|(1+|Y_{uv}|)$ for $u\ne v$.

\emph{$M$ has at most $R=(q+1)(q+2)/2$ positive eigenvalues.} With $x_0=\lambda_1^{1/2}z$ and $x_j=\nu_j^{1/2}g_j$ we have
$X=\sum_jx_jx_j^T-x_0x_0^T$, where $j$ runs from $1$ to $q$. Since $(xx^T)\had(yy^T)=(x\had y)(x\had y)^T$,
\[
  M=\Bigl[\sum_{i=1}^q\sum_{j=1}^q(x_i\had x_j)(x_i\had x_j)^T+(x_0\had x_0)(x_0\had x_0)^T+\sum_{j=1}^qx_jx_j^T\Bigr]
   -\Bigl[2\sum_{j=1}^q(x_0\had x_j)(x_0\had x_j)^T+x_0x_0^T\Bigr].
\]
Both brackets are positive semidefinite. In the double sum the pairs $(i,j)$ and $(j,i)$ belong to the same vector. So the first bracket
has rank at most $q(q+1)/2+1+q=R$, and (F2) shows that $\np(M)\le R$.

\emph{Scaling.} Let $D$ be the diagonal matrix with the entries $(1+y_v)^{-1/2}$, and let $N=DMD$. By (F3), $\np(N)\le R$. By
\eqref{eq:entries}, $N_{vv}=y_v=Y_{vv}$. Since $Y$ is positive semidefinite, $|Y_{uv}|\le\sqrt{y_uy_v}$, and by the inequality of Cauchy and
Schwarz
\[
  1+|Y_{uv}|\le1\cdot1+\sqrt{y_u}\sqrt{y_v}\le\sqrt{(1+y_u)(1+y_v)} .
\]
So for $u\ne v$ we have $|N_{uv}|\le|Y_{uv}|(1+|Y_{uv}|)/\sqrt{(1+y_u)(1+y_v)}\le|Y_{uv}|$.

\emph{Conclusion.} Let $\mu_1,\dots,\mu_l$ be the positive eigenvalues of $N$. We have $l\le R$, and therefore
\[
  \tr Y=\tr N\le\sum_i\mu_i\le\sqrt R\,\Bigl(\sum_i\mu_i^2\Bigr)^{1/2}\le\sqrt R\,\Bigl(\sum_{u,v}N_{uv}^2\Bigr)^{1/2}
  \le\sqrt R\,\Bigl(\sum_{u,v}Y_{uv}^2\Bigr)^{1/2}=\sqrt{R\,\tr Y^2} .
\]
Since $\tr Y=\lambda_2+\dots+\lambda_p$ and $\tr Y^2=\lambda_2^2+\dots+\lambda_p^2$, this is \eqref{eq:main}.
\end{proof}

\begin{remark}\label{rem:all}
With $X=W$ and with the whole positive part of $A(G)$ in the place of $Y$, the same proof shows that
$(\lambda_1+\dots+\lambda_p)^2\le\frac{q(q+3)}2(\lambda_1^2+\dots+\lambda_p^2)$. In this case $M$ itself is positive semidefinite.
\end{remark}

\subsection*{How good is the constant?} We compare the two sides of \eqref{eq:main} by their quotient, which is at most $1$. Let $m\ge5$, and
let $K(m,2)$ be the graph whose vertices are the pairs of $m$ points, where two pairs are adjacent if they are disjoint. For $m=5$ this is the
Petersen graph. It has the eigenvalues $\binom{m-2}2$ (once), $1$ (with multiplicity $m(m-3)/2$) and $-(m-3)$ (with multiplicity $m-1$), see
\cite{BH}. So $q=m-1$, and the quotient is
\[
  \frac{m(m-3)/2}{m(m+1)/2}=\frac{m-3}{m+1}=\frac{q-2}{q+2} .
\]
It tends to $1$. Hence the factor $(q+1)(q+2)/2$ in \eqref{eq:main} is asymptotically best possible, and for $q\ge4$ it cannot be replaced by a
number below $(q+1)(q-2)/2$.

If a strongly regular graph attains the absolute bound, then it has $q(q+1)/2-1$ equal positive eigenvalues besides the largest one, and the
quotient is $(q-1)/(q+1)$. Examples are the pentagon with $1/3$, the graph of the $27$ lines on a cubic surface (eigenvalues $10$, $1$ and
$-5$ with multiplicities $1$, $20$ and $6$) with $5/7$, and the McLaughlin graph ($112$, $2$ and $-28$ with multiplicities $1$, $252$ and
$22$) with $21/23$.

The graphs $W(k)$ have more positive eigenvalues for their number of negative ones, but the quotient is not close to $1$. For example, $W(7)$ has the
positive eigenvalues $12$, $4$, $1$ ($14$ times) and $(\sqrt{29}-5)/2$ ($6$ times) and six negative ones. The left side of \eqref{eq:main} is
$19.15\dots^2=366.9\dots$ and the right side is $28\cdot30.22\dots=846.2\dots$, so the quotient is $0.433\dots$. The eigenvalue $4$ is much
larger than the others.

If $\lambda_2,\dots,\lambda_p$ are all equal, more is known: for a graph without the eigenvalue $0$ a theorem of Bell and Rowlinson \cite{BR} on
the multiplicity of an eigenvalue gives $p-1\le q(q+1)/2$ in this case, while \eqref{eq:main} gives $p-1\le(q+1)(q+2)/2$.

\section{Explicit bounds}\label{sec:small}

\subsection{One step}

The determinant of the adjacency matrix is an integer. So if a graph has many positive eigenvalues and none of them is $0$, they cannot all be
small. On the other hand their sum is limited by the few negative eigenvalues. This contradiction becomes stronger if the positive eigenvalues
cannot be nearly equal.

\begin{lemma}\label{lem:product}
Let $1\le m\le N$ with $N\ge2$, and let $t_1,\dots,t_N$ be positive numbers with the sum $1$ and with $t_1^2+\dots+t_N^2\ge1/m$. Then
\[
  t_1t_2\cdots t_N\le\Pi(N,m):=a\Bigl(\frac{1-a}{N-1}\Bigr)^{N-1},\qquad
  a=\frac1N+\sqrt{\Bigl(\frac1m-\frac1N\Bigr)\frac{N-1}N} .
\]
\end{lemma}

\begin{proof}
We fix the sum of squares $w\ge1/m$. If $w=1$, then one of the numbers is $1$, which is impossible. So $w<1$, and there is a largest product, and all
its factors are positive. Let $x\le x'\le x''$ be three of the numbers. If they are changed in such a way that their sum $e_1$ and the sum of
their squares stay the same, then $e_2=xx'+xx''+x'x''$ stays the same as well, and they are the zeros of $T^3-e_1T^2+e_2T-e_3$ with
$e_3=xx'x''$. The largest $e_3$ for which this polynomial has three real zeros is the value of $T^3-e_1T^2+e_2T$ at its local maximum. For this
$e_3$ the two smaller zeros coincide, and all zeros are positive because $e_1,e_2,e_3>0$. So $x=x'$ if the product of all numbers is as large
as possible. This holds for any three of the numbers. Hence all of them except the largest one are equal: there are $N-1$ numbers $b$ and one
number $a_1\ge b$. Put $a_1=\frac1N+x$ with $x\ge0$. From $a_1+(N-1)b=1$ we get
\[
  w=a_1^2+\frac{(1-a_1)^2}{N-1}=\frac1N+\frac N{N-1}\,x^2 .
\]
So $a_1$ grows with $w$. The product $a_1\bigl(\frac{1-a_1}{N-1}\bigr)^{N-1}$ falls with $a_1$ for $a_1\ge1/N$, because its logarithm has the
derivative $\frac1{a_1}-\frac{N-1}{1-a_1}\le0$. So $w=1/m$ is the best case, and then $a_1=a$.
\end{proof}

\begin{proposition}\label{prop:step}
Let $q\ge3$, $F\ge f(q-1)$ and $n\ge F+2$ be integers. Put
\[
  d=n-1-F,\quad N=n-q-1,\quad m=\min\Bigl(N,\frac{(q+1)(q+2)}2\Bigr),\quad c=\frac qm,\quad h=\max(0,q(n-2d)),
\]
and let $d<qn/(q+1)$. Let $P_0$ be the positive solution of $(d+P)^2+cP^2=qd(n-d)$. If
\begin{equation}\label{eq:slope}
  N\Bigl(1-\frac h{2d}\Bigr)>(1+c)\sqrt{\frac{q(n-d)}d}+\frac{qh}{2d}+qc
\end{equation}
and
\begin{equation}\label{eq:det}
  d\cdot P_0^N\cdot\Pi(N,m)\cdot\Bigl(\frac{d+P_0}q\Bigr)^q<1,
\end{equation}
then $f(q)\le n-1$, that is, $\NPO(q+1)\le n$.
\end{proposition}

\begin{proof}
A graph with more than $n$ vertices and $k\le q$ has an induced subgraph with $n$ vertices and $k\le q$. So suppose that there is a graph $G$ with
exactly $n$ vertices and $k(G)\le q$. By Lemma~\ref{lem:basic}(c) it has no eigenvalue $0$, $q$ negative eigenvalues and $n-q=N+1$ positive ones.
By Lemma~\ref{lem:basic}(b) every vertex has degree at least $n-1-F=d$. By Lemma~\ref{lem:basic}(a) we have $f(q-1)\ge2(q-1)$, so $N\ge q-1\ge2$.

Let $L$ be the largest eigenvalue, let $P$ and $Q$ be the sum and the sum of the squares of the $N$ other positive eigenvalues, and let $s=L+P$. It is
well known that $L$ is at least the mean degree $\bar d$. So $L\ge\bar d\ge d$. The trace of $A(G)$ is $0$, so the negative eigenvalues have the sum
$-s$, and the sum of their squares is at least $s^2/q$. The trace of $A(G)^2$ is $n\bar d\le nL$. Finally $Q\ge P^2/m$, by the inequality of Cauchy and
Schwarz if $m=N$ and by Theorem~\ref{thm:inequality} otherwise. Together $L^2+P^2/m+s^2/q\le nL$, or
\begin{equation}\label{eq:trace}
  (L+P)^2+cP^2\le qL(n-L) .
\end{equation}
In particular $L^2<qL(n-L)$, so $L<qn/(q+1)$. For $L$ in this range let $P(L)$ be the positive solution $P$ of the equation that belongs to
\eqref{eq:trace}. Then $P\le P(L)$.

The determinant of $A(G)$ is an integer different from $0$. By Lemma~\ref{lem:product}, applied to the $N$ other positive eigenvalues divided by $P$, and by
the inequality between the arithmetic and the geometric mean for the $q$ negative ones,
\[
  0\le\ln|\det A(G)|\le g(L):=\ln L+N\ln P(L)+\ln\Pi(N,m)+q\ln\frac{L+P(L)}q .
\]
Now we show that $g$ falls for $d\le L<qn/(q+1)$. Then $0\le g(L)\le g(d)$, which contradicts \eqref{eq:det}. Write $P=P(L)$, $s=L+P$ and
$\kappa=q(n-2L)$, so $\kappa\le h$. Differentiation of $(L+P)^2+cP^2=qL(n-L)$ gives
\[
  P'=\frac{\kappa/2-s}{s+cP},\qquad s'=\frac{\kappa/2+cP}{s+cP},\qquad
  (s+cP)\,g'(L)=\frac{s+cP}L-\frac{N(s-\kappa/2)}P+\frac{q(\kappa/2+cP)}s .
\]
We have $P<s$ and $d\le L\le s\le\sqrt{qL(n-L)}$, and \eqref{eq:slope} implies $h<2d\le2s$. So
\[
  \frac{s+cP}L\le(1+c)\sqrt{\frac{q(n-L)}L}\le(1+c)\sqrt{\frac{q(n-d)}d},\qquad
  \frac{N(s-\kappa/2)}P\ge N\Bigl(1-\frac h{2s}\Bigr)\ge N\Bigl(1-\frac h{2d}\Bigr),
\]
and the last term is at most $qh/(2d)+qc$. By \eqref{eq:slope}, $g'(L)<0$.
\end{proof}

\subsection{The table}

We use the proposition again and again: the bound for $f(q)$ in one row is the number $F$ of the next row. Table~\ref{tab:bounds} shows the
results, first with the start $f(4)=15$ from \cite{CFJK} and then with the start $f(5)=21$ from \cite{Ir}. If $n$ is replaced by $n-1$, then one of the
two conditions fails in every row. In all rows
$m=(q+1)(q+2)/2$. The number $g$ is the logarithm of the left side of \eqref{eq:det}. The last column contains the bound
$R(K_{k+1}-e,K_k)$ from \cite[Section 5]{ABDLR} with the values of the survey \cite[Tables Ib and IIIa]{R}. For $k=10$ and $k=11$ it is the bound for
$R(k,k+1)$ that follows from Table~Ib and $R(k,l)\le R(k-1,l)+R(k,l-1)$. Theorem~\ref{thm:small} is contained in the table.

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrrrr}
\toprule
 & & \multicolumn{2}{c}{from $f(4)=15$} & \multicolumn{2}{c}{from $f(5)=21$} & \\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
$k$ & $\NPO(k)\ge$ & $\NPO(k)\le$ & $g$ & $\NPO(k)\le$ & $g$ & Ramsey numbers\\
\midrule
6 & 22 & 34 & $-0.0453$ & 22 & & 202\\
7 & 29 & 64 & $-0.4683$ & 50 & $-0.2059$ & 702\\
8 & 37 & 115 & $-1.1392$ & 99 & $-0.5681$ & 2504\\
9 & 46 & 209 & $-2.9415$ & 186 & $-0.4283$ & 8675\\
10 & 56 & 385 & $-0.1014$ & 354 & $-0.3018$ & 30695\\
11 & 67 & 763 & $-0.1933$ & 711 & $-0.0078$ & 117552\\
12 & 79 & 1648 & $-0.5012$ & 1545 & $-0.3207$ & \\
13 & 92 & 3906 & $-0.1726$ & 3672 & $-0.2161$ & \\
14 & 106 & 10181 & $-0.1817$ & 9582 & $-0.1691$ & \\
\bottomrule
\end{tabular}
\caption{Bounds for $\NPO(k)=f(k-1)+1$. The lower bounds are those in \eqref{eq:known}. The fourth and the sixth column show how far \eqref{eq:det} is from
equality.}
\label{tab:bounds}
\end{table}

Every row can be checked without rounding errors. The left side of \eqref{eq:det} grows with $P_0$ and falls with the number $a$ in
Lemma~\ref{lem:product}. If we replace $P_0$ by a slightly larger fraction and $a$ by a slightly smaller one, \eqref{eq:det} becomes a comparison of two
integers. The program \file{verify.py} does this for all rows.

The effect of Theorem~\ref{thm:inequality} is seen if we put $m=N$, which means that only the inequality of Cauchy and Schwarz is used. Then the bounds
that start from $f(5)=21$ become $54$, $123$, $276$, $641$ and $1585$ for $k=7,\dots,11$.

\subsection{An example for a pocket calculator}

We show that $\NPO(7)\le50$ if $f(5)=21$. Here $q=6$, $F=21$ and $n=50$, so $d=28$, $N=43$, $m=28$, $c=3/14$ and $h=0$. A graph with $50$ vertices and
$k\le6$ would have $6$ negative and $44$ positive eigenvalues, and all degrees would be at least $28$.

The right side of \eqref{eq:slope} is $\frac{17}{14}\sqrt{\frac{6\cdot22}{28}}+\frac{18}{14}<1.215\cdot2.172+1.286<3.93$, which is less than $43$. The
equation for $P_0$ is $(28+P)^2+\frac3{14}P^2=6\cdot28\cdot22=3696$. For $P=31.07$ the left side is $3489.26\dots+206.85\dots>3696$. So $P_0<31.07$. The number
$a$ in Lemma~\ref{lem:product} is $(4+\sqrt{360})/172=0.133568\dots$, the positive zero of $86a^2-4a-1$. So the logarithms of the four factors in \eqref{eq:det}
satisfy
\begin{align*}
  \ln28&<3.3323, & 43\ln31.07&<147.7585,\\
  \ln a+42\ln\tfrac{1-a}{42}&<-165.0168, & 6\ln\tfrac{59.07}6&<13.7218 .
\end{align*}
Their sum is less than $-0.2042$, and \eqref{eq:det} holds.

\begin{remark}\label{rem:count}
A simple count gives a weaker bound without any estimate of eigenvalues:
\begin{equation}\label{eq:count}
  f(q)\le q+1+2f(q-1)+f(q-2)+f(q-3)+\dots+f(1)\qquad(q\ge2).
\end{equation}
Let $k(G)\le q$. Choose vertices $v_0,v_1,\dots,v_t$ one after the other, each one adjacent to all vertices before it, until no vertex is adjacent to all
of them. They form a complete graph with $t$ negative eigenvalues, so $t\le q$. Every other vertex belongs to exactly one of the sets $D_i$, where $D_i$
contains the vertices that are adjacent to $v_0,\dots,v_{i-1}$, but not to $v_i$. By Lemma~\ref{lem:basic}(b), $|D_0|\le f(q-1)$. Let $i\ge1$. The
adjacency matrix $B$ of the complete graph on $v_0,\dots,v_i$ has the inverse $\frac1iJ-I$, where all entries of $J$ are $1$. Every vertex of $D_i$ has
the same vector $b$ of entries in the rows of $v_0,\dots,v_i$, namely $i$ ones and a zero, and $b^TB^{-1}b=i^2/i-i=0$. So the Schur complement of $B$ in the
graph on $v_0,\dots,v_i$ and $D_i$ is just the adjacency matrix of $D_i$, and by a theorem of Haynsworth the numbers $\np$, $\nz$, $\nm$ of the whole matrix are
the sums of those of $B$ and of the Schur complement. Since $B$ has $i$ negative eigenvalues, the graph on $D_i$ has at most $q-i$
nonpositive ones, and $|D_i|\le f(q-i)$. The sum over all $i$ is \eqref{eq:count}. For example, $f(5)\le6+30+9+5+2=52$. For large $q$ the inequality gives
$f(q)=O(\varrho^q)$ with $\varrho=(3+\sqrt5)/2=2.618\dots$.
\end{remark}

\section{The subexponential bound}\label{sec:growth}

\subsection{Three lemmas}

The first lemma is Lovett's result on rectangles in which almost all entries are equal, with the proof of Rothvoss \cite{Ro}, adapted to our case.

\begin{lemma}\label{lem:rectangle}
Let $U$ be a set of $N$ vertices of a graph, let $g\ge1$, and let there be real vectors $\beta_u,\gamma_u$ for $u\in U$ with
\[
  |\beta_u|^2\le g,\qquad|\gamma_u|^2\le g,\qquad\ip{\beta_u}{\gamma_v}=1-2a_{uv}\qquad\text{for all }u,v\in U .
\]
Let $K\ge1$ and $t=\lceil\frac{\pi g}4\ln(2K)\rceil$. Then there are sets $X,Y\subseteq U$ with at least $4^{-t-1}N$ elements each such that $a_{uv}$ has the
same value for all pairs $(u,v)\in X\times Y$ with at most $|X||Y|/K$ exceptions.
\end{lemma}

\begin{proof}
All inner products $\ip{\beta_u}{\gamma_v}$ are $1$ or $-1$. Let $\varepsilon$ be the value that at least half of the $N^2$ pairs $(u,v)\in U\times U$ have. We call these
pairs good and the others bad. Let $\xi$ be a random vector whose coordinates are independent with the standard normal distribution. We say that $u$ passes on
the left if $\ip{\beta_u}\xi\ge0$, and that $v$ passes on the right if $\varepsilon\ip{\gamma_v}\xi\ge0$. If $\rho$ is the cosine of the angle between $\beta_u$ and
$\gamma_v$, then both happen with probability $\frac14+\frac{\varepsilon\arcsin\rho}{2\pi}$ (Sheppard's formula). Since $|\ip{\beta_u}{\gamma_v}|=1$, we have
$|\rho|\ge1/g$ and so $|\arcsin\rho|\ge1/g$. The sign of $\rho$ is $\varepsilon$ for a good pair and $-\varepsilon$ for a bad one. With $\delta=1/(2\pi g)$ the probability is
therefore at least $\frac14+\delta$ for a good pair and at most $\frac14-\delta$ for a bad pair.

Now take $t$ independent random vectors $\xi$. Let $X$ be the set of all $u\in U$ that pass on the left every time, and $Y$ the set of all $v\in U$ that pass on the
right every time. A good pair belongs to $X\times Y$ with probability at least $(\frac14+\delta)^t$, and a bad pair with probability at most
\[
  \Bigl(\frac14-\delta\Bigr)^t=\Bigl(\frac{1-4\delta}{1+4\delta}\Bigr)^t\Bigl(\frac14+\delta\Bigr)^t\le e^{-8\delta t}\Bigl(\frac14+\delta\Bigr)^t
  \le\frac1{2K}\Bigl(\frac14+\delta\Bigr)^t,
\]
because $8\delta t=4t/(\pi g)\ge\ln(2K)$. There are at least $N^2/2$ good and at most $N^2/2$ bad pairs. So the
number of good pairs in $X\times Y$ minus $K$ times the number of bad pairs in $X\times Y$ has an expectation of at least
\[
  \frac{N^2}2\Bigl(\frac14+\delta\Bigr)^t\Bigl(1-\frac12\Bigr)\ge4^{-t-1}N^2 .
\]
Take an outcome for which the difference is at least this number. Then there are at most $|X||Y|/K$ bad pairs in $X\times Y$, and $|X||Y|\ge4^{-t-1}N^2$. As
$|X|\le N$ and $|Y|\le N$, both sets have at least $4^{-t-1}N$ elements.
\end{proof}

\begin{lemma}\label{lem:sample}
Let $H$ be a graph with $m$ vertices, let $0<c\le1$, and suppose that at least $r\ge1$ eigenvalues of $H$ are at most $-cm$. Let $s\ge64r^2/c^4$. Then $H$ has an
induced subgraph with at most $s$ vertices and at least $r$ negative eigenvalues.
\end{lemma}

\begin{proof}
If $m\le s$, we take $H$ itself. Let $m>s$. Let $x_1,\dots,x_r$ be orthonormal eigenvectors for eigenvalues $-\nu_1,\dots,-\nu_r$ with $cm\le\nu_i\le m$, and let
$A=A(H)$. From $x_i=-\nu_i^{-1}Ax_i$ and the inequality of Cauchy and Schwarz we get
\begin{equation}\label{eq:flat}
  x_i(u)^2\le\frac m{(cm)^2}=\frac1{c^2m}\qquad\text{for all vertices }u .
\end{equation}
We choose a random set $S$ of vertices that contains every vertex with probability $p=s/(2m)$, independently. Let $B$ be the symmetric $r\times r$ matrix with the
entries
\[
  B_{ij}=\sum_{u,w\in S}x_i(u)\,a_{uw}\,x_j(w) .
\]
Since $a_{uu}=0$, only pairs $u\ne w$ matter, and they are in $S$ with probability $p^2$. So the expectation of $B$ is the diagonal matrix $E$ with the entries
$-p^2\nu_i$.

\emph{Variance.} Fix $i$ and $j$. Let $C_{uw}=x_i(u)a_{uw}x_j(w)$ and $T_u=\sum_w(C_{uw}+C_{wu})$. The variance of $B_{ij}$ is the sum of $C_{uw}C_{u'w'}$ times the
covariance of the events $u,w\in S$ and $u',w'\in S$, over all pairs of ordered pairs of different vertices. This covariance is $0$ if $\{u,w\}$ and $\{u',w'\}$ are
disjoint, $p^3-p^4$ if they have exactly one common element, and $p^2-p^4$ if they are equal. The products $C_{uw}C_{u'w'}$ with $\{u,w\}=\{u',w'\}$ have the sum
$D=\sum_{u,w}(C_{uw}^2+C_{uw}C_{wu})$. In $\sum_uT_u^2$ every product is counted once for each common element. So the products with exactly one common element have the
sum $\sum_uT_u^2-2D$, and
\[
  \mathrm{Var}(B_{ij})=(p^3-p^4)\Bigl(\sum_uT_u^2-2D\Bigr)+(p^2-p^4)D=(p^3-p^4)\sum_uT_u^2+p^2(1-p)^2D .
\]
Here $D\le2\sum_{u,w}C_{uw}^2\le2\sum_{u,w}x_i(u)^2x_j(w)^2=2$. Since $x_i$ and $x_j$ are eigenvectors, $T_u=x_i(u)(Ax_j)(u)+x_j(u)(Ax_i)(u)=-(\nu_i+\nu_j)x_i(u)x_j(u)$, and
\eqref{eq:flat} gives $\sum_uT_u^2\le(2m)^2\cdot\frac1{c^2m}=\frac{4m}{c^2}$. Therefore
\[
  \mathrm{Var}(B_{ij})\le\frac{4p^3m}{c^2}+2p^2 .
\]

\emph{Conclusion.} We have $pm=s/2\ge32r^2/c^4$. So $4r^2p^3m/c^2\le p^4c^2m^2/8$, and $2r^2p^2\le p^4c^2m^2/8$ because $p^2m^2\ge1024r^4/c^8\ge16r^2/c^2$. Hence the
expected sum of the squares of all entries of $B-E$ is at most $p^4c^2m^2/4$. By Markov's inequality this sum is less than $p^4c^2m^2$ with probability at least $3/4$.
Also $|S|\le s$ with probability at least $1/2$, since the expectation of $|S|$ is $s/2$. So there is a set $S$ with both properties. For this $S$ all eigenvalues of
$B-E$ are smaller than $p^2cm$ in absolute value, and those of $E$ are at most $-p^2cm$. So the form of $B$ is negative for all vectors different from $0$. For real
numbers $\eta_1,\dots,\eta_r$ that are not all $0$ let $\zeta$ be the restriction of $\sum_i\eta_ix_i$ to $S$. Then
$\zeta^TA(H[S])\zeta=\sum_{i,j}\eta_iB_{ij}\eta_j<0$. In particular $\zeta\ne0$, so these vectors form a space of dimension $r$, and $\nm(H[S])\ge r$ by (F1).
\end{proof}

\begin{lemma}\label{lem:halves}
Let $S_1$ and $S_2$ be disjoint sets of vertices of a graph $G$ such that all pairs or no pairs in $S_1\times S_2$ are edges. Then
$\nm(G[S_1\cup S_2])\ge\nm(G[S_1])+\nm(G[S_2])-1$.
\end{lemma}

\begin{proof}
By (F1) there is a space of dimension $\nm(G[S_1])+\nm(G[S_2])$ on which the form of the disjoint union of $G[S_1]$ and $G[S_2]$ is negative for $x\ne0$. The form of
$G[S_1\cup S_2]$ is the same or arises from it by adding $2\sigma_1(x)\sigma_2(x)$, where $\sigma_i(x)$ is the sum of the coordinates of $x$ in $S_i$. In the second case we
restrict the space to the vectors with $\sigma_1(x)=0$. This costs at most one dimension.
\end{proof}

\subsection{One step of the recursion}

In this subsection $G$ is a graph with $\nm(G)\le q$. For integers $r,s\ge1$ we call a set $U$ of vertices \emph{$(r,s)$-bounded} if $\nm(G[S])<r$ for every $S\subseteq U$
with $|S|\le s$. Subsets of $(r,s)$-bounded sets are $(r,s)$-bounded.

\begin{proposition}\label{prop:halving}
Let $r\ge2$ and $s\ge32r^2q^4$ be integers, and let $U$ be a nonempty $(r,2s)$-bounded set of vertices. Put
\[
  r'=\Bigl\lceil\frac{r+1}2\Bigr\rceil,\qquad g=9+8\sqrt{r-1},\qquad K=37s^2,\qquad t=\Bigl\lceil\frac{\pi g}4\ln(2K)\Bigr\rceil .
\]
Then $U$ contains an $(r',s)$-bounded set $U'$ with $|U'|\ge|U|/(12\cdot4^{t+1})$.
\end{proposition}

\begin{proof}
Let $m=|U|$ and $H=G[U]$.

\emph{Short vectors.} Let $-\nu_1,-\nu_2,\dots$ be the negative eigenvalues of $H$. By (F1) there are at most $q$ of them. Fewer than $r$ of the numbers $\nu_j$ are at least
$m/q$. Otherwise Lemma~\ref{lem:sample} with $c=1/q$ and with $2s\ge64r^2q^4$ in the place of $s$ gives a set $S\subseteq U$ with $|S|\le2s$ and $\nm(G[S])\ge r$, but $U$ is
$(r,2s)$-bounded. We write $A(H)=Y-W$, where $Y$ and $W$ are the positive semidefinite matrices that come from the positive and from the negative eigenvalues. The diagonal of
$A(H)$ is $0$, so $Y_{uu}=W_{uu}=:w_u$. The sum of the $\nu_j^2$ is at most $\tr A(H)^2\le m^2$. Therefore
\[
  \sum_{u\in U}w_u=\tr W=\sum_j\nu_j\le\sqrt{r-1}\,\Bigl(\sum_j\nu_j^2\Bigr)^{1/2}+q\cdot\frac mq\le\bigl(\sqrt{r-1}+1\bigr)m .
\]
So the set $U_1$ of all $u\in U$ with $w_u\le2(\sqrt{r-1}+1)$ has at least $m/2$ elements. There are vectors $y_u$ and $z_u$ with $Y_{uv}=\ip{y_u}{y_v}$ and
$W_{uv}=\ip{z_u}{z_v}$. We put
\[
  \beta_u=(1,\sqrt2\,y_u,\sqrt2\,z_u),\qquad\gamma_u=(1,-\sqrt2\,y_u,\sqrt2\,z_u) .
\]
Then $\ip{\beta_u}{\gamma_v}=1-2Y_{uv}+2W_{uv}=1-2a_{uv}$, and $|\beta_u|^2=|\gamma_u|^2=1+4w_u\le g$ for $u\in U_1$.

\emph{A rectangle.} Lemma~\ref{lem:rectangle} gives sets $X,Y\subseteq U_1$. Let $M$ be the number of elements of the smaller one, so $M\ge4^{-t-1}m/2$. If $M\le2$, then
$m\le4\cdot4^{t+1}$, and we can take a single vertex for $U'$. Now let $M\ge3$. If we choose subsets of $X$ and $Y$ with exactly $M$ elements at random, the expected number of
exceptions between them is at most $M^2/K$. So we may assume that $|X|=|Y|=M$ and that there are at most $M^2/K$ exceptions. We divide $X\cap Y$ into two parts whose sizes
differ by at most $1$, and take one part away from $X$ and the other one from $Y$. This gives disjoint sets $X_1$ and $Y_1$ with at least $\lfloor M/2\rfloor\ge M/3$ elements each
and with at most $M^2/K$ exceptions in $X_1\times Y_1$.

\emph{One side is simpler.} We choose as many disjoint sets $S\subseteq X_1$ with $|S|\le s$ and $\nm(G[S])\ge r'$ as possible, and in the same way as many as possible in $Y_1$.
Suppose that the sets in $X_1$ cover at least half of $X_1$ and those in $Y_1$ at least half of $Y_1$. Then there are at least $|X_1|/(2s)$ sets in $X_1$ and at least
$|Y_1|/(2s)$ sets in $Y_1$. This makes at least
\[
  \frac{|X_1||Y_1|}{4s^2}\ge\frac{M^2}{36s^2}>\frac{M^2}{37s^2}=\frac{M^2}K
\]
pairs $S_1\subseteq X_1$, $S_2\subseteq Y_1$. The products $S_1\times S_2$ are disjoint, so one of them contains no exception. By Lemma~\ref{lem:halves} the set $S_1\cup S_2$ has at least
$2r'-1\ge r$ negative eigenvalues. It has at most $2s$ elements, and this contradicts the assumption that $U$ is $(r,2s)$-bounded.

So in $X_1$ or in $Y_1$ more than half of the vertices are not covered. Let $U'$ be the set of these vertices. Since the choice of the sets $S$ cannot be extended, $U'$ is
$(r',s)$-bounded. It has at least $M/6\ge4^{-t-1}m/12$ elements.
\end{proof}

\subsection{The proof of Theorem~\ref{thm:growth}}

Let $q\ge2$, and let $G$ be a graph with $n$ vertices and $k(G)\le q$. Let $L=\lceil\log_2q\rceil$, $r_0=q+1$ and $r_{i+1}=\lceil(r_i+1)/2\rceil$. Then
$r_{i+1}-1=\lceil(r_i-1)/2\rceil$, so $r_i-1=\lceil q/2^i\rceil$, and $r_L=2$. Let
\[
  s_i=2^{L-i}\cdot64(q+1)^2q^4\qquad(0\le i\le L) .
\]
The set $U_0$ of all vertices is $(r_0,s_0)$-bounded, because $\nm(G)\le q$. For $0\le i<L$ we apply Proposition~\ref{prop:halving} to $U_i$ with $r=r_i$ and $s=s_{i+1}$. This is
possible since $2s_{i+1}=s_i$ and $s_{i+1}\ge64(q+1)^2q^4\ge32r_i^2q^4$. We get an $(r_{i+1},s_{i+1})$-bounded set $U_{i+1}\subseteq U_i$. If $t_i$ is the number $t$ of this
step, then
\begin{equation}\label{eq:total}
  n\le|U_L|\prod_{i=0}^{L-1}12\cdot4^{t_i+1} .
\end{equation}

\emph{The last set.} We show that $|U_L|\le2q$. The set $U_L$ is $(2,s_L)$-bounded and $s_L\ge4$. So no induced subgraph of $G[U_L]$ with at most four vertices has two negative
eigenvalues. The triangle has the eigenvalues $2,-1,-1$, two disjoint edges have $1,1,-1,-1$, and the path with four vertices has $(\pm1\pm\sqrt5)/2$. So none of these three
graphs is an induced subgraph of $G[U_L]$. A shortest odd cycle with at least five vertices would contain an induced path with four vertices. So $G[U_L]$ is bipartite. If two
vertices in the same component, but in different classes, were not adjacent, then a shortest path between them would begin with an induced path with four vertices. So every
component is a complete bipartite graph or a single vertex. Since there are no two disjoint edges as an induced subgraph, at most one component has an edge. Hence $U_L$ contains at
least $|U_L|/2$ vertices without an edge between them. These have only the eigenvalue $0$, so there are at most $k(G)\le q$ of them.

\emph{The size of the product.} The numbers $s_i$ are at most $2q\cdot64(q+1)^2q^4$, so $\ln(2K)=\ln(74s_{i+1}^2)\le C_1\log q$ and $t_i\le C_2(1+\sqrt{r_i-1})\log q$ with
absolute constants $C_1$ and $C_2$. Since $r_i-1\le q/2^i+1$,
\[
  \sum_{i=0}^{L-1}\sqrt{r_i-1}\le L+\sqrt q\sum_{i=0}^\infty2^{-i/2}\le L+3.5\sqrt q .
\]
From \eqref{eq:total} we get $\log_2n\le\log_2(2q)+\sum_{i<L}\bigl(\log_212+2(t_i+1)\bigr)\le C\sqrt q\log q$, because $L\le1+\log_2q$. This proves the bound for $f(q)$. The bound for
the number of positive eigenvalues follows with Lemma~\ref{lem:basic}(d).\qed

\begin{remark}
(a) About $G$ we have used only that the entries of $A(G)$ are $0$ or $1$, that the diagonal is $0$, and that $\nm(G)\le q$. The assumption $k(G)\le q$ is needed only for the last
set.

(b) We have not tried to find a small constant $C$. For small $q$ the bounds in Section~\ref{sec:small} are much better.

(c) Without Lemma~\ref{lem:sample} one still has $\tr W\le\sqrt q\,m$ in every step. Then $s_L=4$ is large enough, and the same proof gives the weaker bound
$2^{O(\sqrt q\log^2q)}$.

(d) A graph is called twin-free if no two vertices have the same neighbors. Torga\v{s}ev proved that for every $q$ there are only finitely many twin-free graphs with $q$ negative
eigenvalues, and Basso \cite{B} showed that they have at most $2^{R(q+2,q+2)}$ vertices. A twin-free graph of rank $\varrho$ has $O(2^{\varrho/2})$ vertices by a theorem of Kotlov and
Lov\'asz \cite{KL}. Since a graph with $q$ negative eigenvalues has rank at most $f(q)$, Theorem~\ref{thm:growth} improves Basso's bound to $2^{2^{O(\sqrt q\log q)}}$.
\end{remark}

\section{Open questions}\label{sec:open}

(1) Is $f(q)$ bounded by a polynomial in $q$? This is the question of \cite{AEKPT} and \cite{EKPS}. The known lower bounds are powers of $q$.

(2) Can the logarithm in Theorem~\ref{thm:growth} be removed? For matrices of rank $r$ Sudakov and Tomon \cite{ST} removed it from Lovett's bound, but their argument uses the rank,
and our matrices have large rank. Balla, Hambardzumyan and Tomon \cite[Section 4]{BHT} have a version of Lemma~\ref{lem:rectangle} for matrices with a bounded factorization norm. It
contains the same logarithm. A preprint of December 2026 \cite{Lu} announces a much better bound than Lovett's for matrices of small rank. We do not know whether its
method can be used here.

(3) What is the best factor $c(q)$ in \eqref{eq:main}? By Section~\ref{sec:inequality} it lies between $(q+1)(q-2)/2$ and $(q+1)(q+2)/2$ for $q\ge4$.

(4) What is $\NPO(7)$? We know that it is at least $29$ and at most $50$. For $n\le35$ and $q=6$ inequality \eqref{eq:main} says nothing more than the inequality of Cauchy and Schwarz.

\section{Programs}\label{sec:programs}

Two programs in Python are in the ancillary files. They need no other packages and run for a few seconds. The program \file{verify.py} proves all rows of
Table~\ref{tab:bounds} by comparisons of integers, and shows that one of the conditions \eqref{eq:slope} and \eqref{eq:det} fails if $n$ is replaced by $n-1$. It also tests
inequality \eqref{eq:main} on all graphs with at most five vertices, on random graphs and on the graphs $K(m,2)$ and $W(7)$, the formula for the variance in
Lemma~\ref{lem:sample} for $40$ matrices with fractions and all subsets, Lemma~\ref{lem:halves} for $1500$ pairs of graphs, the last step of the proof of
Theorem~\ref{thm:growth} for all graphs with at most five vertices, and the numbers $r_i$ and $s_i$.

The program \file{second\_check.py} shares no code with it. It computes the table with logarithms of $50$ digits, checks every rounding in the example $\NPO(7)\le50$, counts signs of
eigenvalues by elimination in fractions, tests \eqref{eq:main} with intervals that contain the eigenvalues, and takes random sets as in Lemma~\ref{lem:sample} for two graphs. Apart
from the table, the proofs in this paper do not depend on the programs. Theorem~\ref{thm:growth} says nothing about graphs that are small enough for a test.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.

\end{document}